\documentclass[11pt]{article}
\usepackage[a4paper,margin=26mm]{geometry}
\usepackage{amsmath,amssymb,amsthm,mathtools,microtype}
\usepackage[hidelinks]{hyperref}
\hypersetup{pdfauthor={Alexandr Martinevski},pdftitle={CF Dependence P13},pdfsubject={DOI: 10.5281/zenodo.23355678},pdfkeywords={CF Dependence, P13, 10.5281/zenodo.23355678}}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\newtheorem{proposition}[theorem]{Proposition}
\newcommand{\D}{\mathbb D}
\newcommand{\T}{\mathbb T}
\newcommand{\E}{\mathbb E}
\newcommand{\R}{\mathbb R}
\newcommand{\C}{\mathbb C}
\newcommand{\law}{\mathcal L}
\newcommand{\calE}{\mathcal E}
\newcommand{\dist}{\operatorname{dist}}
\title{Sharp Wasserstein stability of a multivariate\newline characteristic-function defect}
\author{Alexandr Martinevski\\
\small Independent Researcher, Lithuania\\
\small \href{mailto:math@a-martinevski.com}{\texttt{math@a-martinevski.com}}\\
\small ORCID: \href{https://orcid.org/0009-0000-4230-4414}{0009-0000-4230-4414}}
\date{13 October 2026}
\begin{document}
\maketitle
\noindent\small\textbf{Zenodo DOI:} \href{https://doi.org/10.5281/zenodo.23355678}{10.5281/zenodo.23355678}\normalsize\par\smallskip
\begin{abstract}
For a law on the closed unit polydisk, consider the difference between
its product moment and the product of its coordinate means.
The sharp universal bound is attained by a common fair sign on two
phases, up to coordinate rotations. We prove that, for every fixed
$d\ge3$ and finite $p\ge1$, a deficit $\Delta$ from this bound controls
the Wasserstein distance to the entire equality orbit by
$K_{d,p}\Delta^{1/(2p)}$ whenever
$0\le\Delta\le\delta_d$, for an explicit positive threshold
$\delta_d$.
The argument separates location from mass: an exact telescoping
inequality propagates the full deficit to partial products; three
coordinates synchronize their centered fluctuations to one almost
fair sign; restoring fairness transports the excess mass across a
nonzero two-point gap. The exponent is optimal for every $p$, even
after optimizing all coordinate phases. We compute its leading
coefficient on biased extremizers and an exact formula for their
$W_2$ distance to the full orbit. A structured discrepancy that keeps
location and mass errors separate has the sharper, and optimal,
square-root rate.
\end{abstract}

\section{The problem and its two different errors}\label{sec:intro}
Let $\D=\{z\in\C:|z|\le1\}$ and $\T=\partial\D$.
For a Borel probability law $P$ on $\D^d$, set
\begin{equation}\label{eq:defect}
 D(P)=\left|\E\prod_{j=1}^d Z_j-\prod_{j=1}^d\E Z_j\right|,
 \qquad Z\sim P.
\end{equation}
At fixed frequencies, $Z_j=e^{it_jX_j}$ gives a characteristic-function
factorization defect. Working on the whole polydisk also allows
radial perturbations and does not impose independence.

The sharp value and exact extremizers are known from the companion
profile theorem \cite[Theorems~2.1, 3.1, 4.1 and 4.3]{P01}.
General stability results for H\"older inequalities
\cite{Aldaz,CarlenFrankLieb,LengLu2026} form part of the background;
we address instead a full $W_p$ distance to a complex phase orbit.
Unlike functional H\"older stability, our question concerns the distance of an entire joint law to a complex phase orbit. Can almost maximality determine that law, rather than merely its means? Coordinate means forget both dependence and the division of mass between candidate extremal atoms.

Fix $d\ge3$. Let $\theta=\theta_d$ be the unique nondegenerate maximizer
of
\begin{equation}\label{eq:scalar}
 g_d(t)=\cos^dt-\cos(dt),\qquad 0\le t\le\pi/d,
 \qquad C=C_d=g_d(\theta).
\end{equation}
We use from \cite{P01} the facts
\begin{equation}\label{eq:scalarinputs}
 \frac{\pi}{d+1}<\theta<\frac{\pi}{d},\quad
 g_d''(\theta)<0,\quad
 \sin(d\theta)=\sin\theta\cos^{d-1}\theta,\quad
 C>1+\cos^d(\pi/d)>1.
\end{equation}
Write $c=\cos\theta$, $s=\sin\theta$, and define
\begin{equation}\label{eq:orbit}
 a_\pm=(e^{\pm i\theta},\ldots,e^{\pm i\theta}),\quad
 P_0=\tfrac12(\delta_{a_+}+\delta_{a_-}),\quad
 \calE_d=\{(U_\omega)_\#P_0:\omega\in\T^d\},
 \qquad U_\omega z=(\omega_jz_j)_{j=1}^d.
\end{equation}
This is the entire equality family. We measure distances using the
Euclidean metric on $\C^d$ and write
\[
 W_p(P,Q)=\inf_{\pi\in\Pi(P,Q)}
       \left(\int\|z-w\|_2^p\,d\pi(z,w)\right)^{1/p},
 \qquad 1\le p<\infty.
\]
All supports here are compact. Couplings, the triangle inequality,
and compactness for $W_p$ are used in their usual sense
\cite[Chapters~4 and 6]{Villani}.

Put $\Delta(P)=C-D(P)$. For $|\eta|\le1$, let
\begin{equation}\label{eq:biased}
 P_\eta=\tfrac{1+\eta}{2}\delta_{a_+}
       +\tfrac{1-\eta}{2}\delta_{a_-},
 \qquad L_d=\|a_+-a_-\|_2=2\sqrt d\,s.
\end{equation}
This family changes only the weights, not the atom locations.
It distinguishes the two errors responsible for the sharp exponent.

\begin{theorem}[Stability and its optimal exponent]\label{thm:main}
For each fixed $d\ge3$ and $1\le p<\infty$ there are
$\delta_d>0$ and $K_{d,p}<\infty$ such that
\begin{equation}\label{eq:main}
 \dist_{W_p}(P,\calE_d)\le K_{d,p}\Delta(P)^{1/(2p)},
 \qquad 0\le\Delta(P)\le\delta_d.
\end{equation}
The exponent cannot be increased. More precisely, with
\begin{equation}\label{eq:biascurvature}
 b_d=\binom d2c^{d-2}s^2
      -\frac{(d-1)^2c^{2d-2}s^2}{2C}>0,
\end{equation}
one has
\begin{align}
 \Delta(P_\eta)&=b_d\eta^2+O_d(\eta^4),\label{eq:biasdeficit}\\
 \dist_{W_p}(P_\eta,\calE_d)^p
       &=\tfrac12L_d^p|\eta|+o_{d,p}(|\eta|).\label{eq:orbitasymptotic}
\end{align}
Consequently
\begin{equation}\label{eq:limitratio}
 \lim_{\eta\to0}\frac{\dist_{W_p}(P_\eta,\calE_d)}
                         {\Delta(P_\eta)^{1/(2p)}}
 =2^{1-1/p}\sqrt d\,s\,b_d^{-1/(2p)}.
\end{equation}
For $p=2$ the orbit distance is exact for every $|\eta|\le1$:
\begin{equation}\label{eq:exactW2}
 \dist_{W_2}(P_\eta,\calE_d)^2
 =2d\left(1-\sqrt{1-2s^2|\eta|+s^2\eta^2}\right).
\end{equation}
\end{theorem}

The proof first bounds angular and joint-law errors, then pays for
the remaining imbalance of the sign. The geometric approximation is
of order $\sqrt\Delta$ in $W_2$; a mass error of the same order costs
$\Delta^{1/(2p)}$ in $W_p$. Thus an optimal exponent does not assert
an optimal universal coefficient $K_{d,p}$. Explicit sufficient
constants are given below.

Quantitative forms of H\"older's inequality already control the
Hilbert-space discrepancy from equality; see
\cite[identity~(2.0.2) and Theorem~2.2]{Aldaz}.
General duality methods for transferring functional stability are
developed in \cite{Carlen}. Our problem has an additional joint-law
step: the product-defect loss must reveal a bilinear covariance, and
three coordinates must select one common sign. The final mass
constraint concerns transport to an orbit of probability laws, not
just the alignment of two normalized functions. The elementary
Hilbert-space and transport tools themselves are not new.

\section{The angle profile and natural localization}\label{sec:angles}
Coordinate rotations preserve $D$ and are isometries. Normalize
$\E Z_j=r_j\ge0$, and write
\[
 r_j=\cos\alpha_j,\qquad S=\sum_j\alpha_j,\qquad
 \bar\alpha=S/d,\qquad R=\prod_jr_j.
\]
The prescribed-mean theorem \cite[Theorem~2.1]{P01} gives
\begin{equation}\label{eq:profile}
 D(P)\le\Phi(\boldsymbol\alpha)
 :=R-\cos(\min\{S,\pi\}).
\end{equation}
We recall the statement without repeating its proof.

Define two positive scalar moduli
\begin{equation}\label{eq:angleconstants}
 \varrho_d=\cos^d(\pi/d),\qquad
 \chi_d=\min_{0\le t\le\pi/d}
 \begin{cases}
  (C-g_d(t))/(t-\theta)^2,&t\ne\theta,\\
  -g_d''(\theta)/2,&t=\theta,
 \end{cases}
 \qquad A_d^{\rm ang}=\frac4{\varrho_d}+\frac d{\chi_d}.
\end{equation}
The minimum is positive by uniqueness and nondegeneracy in P01,
not by the stability theorem being proved. To keep all subsequent
trigonometric denominators away from zero, choose the geometric radius
\begin{equation}\label{eq:radius}
 \omega_d=\tfrac12\min\{\theta,\pi/2-\theta,(\pi-d\theta)/d\},
\end{equation}
and set
\begin{equation}\label{eq:threshold}
 \delta_d=\min\left\{1,\frac{C-1-\varrho_d}{2},
          \frac{\varrho_d}{2},\frac{\omega_d^2}{A_d^{\rm ang}}\right\}.
\end{equation}
Every entry is strictly positive. The choices are sufficient margins,
not optimal thresholds.

\begin{lemma}[A nonnegative decomposition of the deficit]\label{lem:angles}
If $\Delta(P)\le\delta_d$, then $S<\pi$, all $r_j>0$, and
\begin{equation}\label{eq:decomposition}
 \Delta(P)=[C-g_d(\bar\alpha)]
   +[\cos^d\bar\alpha-R]+[\Phi(\boldsymbol\alpha)-D(P)].
\end{equation}
All three summands are nonnegative. Moreover, with
$V=\sum_j(\alpha_j-\bar\alpha)^2$,
\begin{align}
 |\bar\alpha-\theta|^2&\le\Delta/\chi_d,\label{eq:scalarcontrol}\\
 V&\le-2\log(1-\Delta/\varrho_d),\label{eq:variancecontrol}\\
 \sum_j(\alpha_j-\theta)^2&\le A_d^{\rm ang}\Delta.
 \label{eq:anglecontrol}
\end{align}
In particular $|\alpha_j-\theta|\le\omega_d$.
\end{lemma}
\begin{proof}
If $S\ge\pi$, concavity of $\log\cos$ bounds the profile by
$1+\varrho_d<C-\delta_d$. If one $r_j$ is zero, the profile is at
most $1$, also impossible. Thus $S<\pi$ and all logarithms below
are defined. Adding and subtracting the scalar envelope gives
\eqref{eq:decomposition}. Its nonnegativity follows from
\eqref{eq:profile}, Jensen's inequality, and maximality of $g_d(\theta)$.
The first summand and \eqref{eq:angleconstants} imply
\eqref{eq:scalarcontrol}.
Since $(\log\cos t)''=-\sec^2t\le-1$,
\[
 R\le\cos^d\bar\alpha\,e^{-V/2},\qquad
 \Delta\ge\varrho_d(1-e^{-V/2}).
\]
This proves \eqref{eq:variancecontrol}. For
$0\le\Delta/\varrho_d\le1/2$,
$-\log(1-\Delta/\varrho_d)\le2\Delta/\varrho_d$.
Finally use the orthogonal decomposition
$\sum_j(\alpha_j-\theta)^2=V+d(\bar\alpha-\theta)^2$
and the definition of $\delta_d$.
\end{proof}

\section{The full deficit is inherited by every subproduct}\label{sec:inherit}
The angle estimate does not yet identify a joint law. We must use the
last, joint-law summand of \eqref{eq:decomposition}. For nonempty
$I\subset[d]$, put
\begin{equation}\label{eq:subset}
 R_I=\prod_{i\in I}r_i,\quad S_I=\sum_{i\in I}\alpha_i,
 \quad u_I=\E\prod_{i\in I}Z_i,\quad t_I=|u_I-R_I|,
 \quad B_I=R_I-\cos S_I,\quad \ell_I=B_I-t_I.
\end{equation}
On the unsaturated region the same profile theorem gives $\ell_I\ge0$.
The following exact estimate avoids accumulating an unspecified
constant at each removed coordinate.

\begin{lemma}[Telescoping loss and an exposed pair covariance]\label{lem:inherit}
Suppose $0<\alpha_i<\pi/2$ and $S<\pi$. For every
$2\le|I|\le d$,
\begin{equation}\label{eq:telescoping}
 0\le\ell_I\le\frac{\sin S_I}{\sin S}\ell_{[d]}.
\end{equation}
For distinct $i,j,k$, write $s_i=\sin\alpha_i$ and
\[
 e_{ij}=s_is_j+\Re\E[(Z_i-r_i)(Z_j-r_j)].
\]
Then
\begin{equation}\label{eq:pairloss}
 0\le e_{ij}\le\ell_{\{i,j\}}+
                  \frac{\ell_{\{i,j,k\}}}{r_ir_js_k}.
\end{equation}
\end{lemma}
\begin{proof}
For $k\notin I$, the centered-product identity and complex
Cauchy--Schwarz give
\[
 t_{I\cup\{k\}}\le r_kt_I+s_k\sqrt{1-|u_I|^2}
 \le h_{I,k}(t_I),\qquad
 h_{I,k}(t)=r_kt+s_k\sqrt{1-(R_I-t)^2}.
\]
The last step uses $|u_I|\ge|R_I-t_I|$. On $[0,B_I]$,
\[
 h''_{I,k}(t)=\frac{-s_k}{[1-(R_I-t)^2]^{3/2}}<0,
 \quad h_{I,k}(B_I)=B_{I\cup\{k\}},\quad
 h'_{I,k}(B_I)=\frac{\sin S_{I\cup\{k\}}}{\sin S_I}>0.
\]
Consequently
\[
 \ell_{I\cup\{k\}}\ge h(B_I)-h(t_I)
 \ge\frac{\sin S_{I\cup\{k\}}}{\sin S_I}\ell_I.
\]
Successive coefficients cancel along any chain from $I$ to $[d]$,
proving \eqref{eq:telescoping}.

For \eqref{eq:pairloss}, let $u=u_{\{i,j\}}$, $R=r_ir_j$,
$t=|u-R|$, and
\[
 a=\sqrt{1-(R-t)^2},\qquad b=\sqrt{1-|u|^2}.
\]
Both are in $[0,1]$ and $a\ge b$. The triple inequality and the monotonicity of $h$ give
\[
 \ell_{\{i,j,k\}}\ge B_{\{i,j,k\}}-h(t)+s_k(a-b)
 \ge s_k(a-b).
\]
Therefore
\[
 |u|^2-(R-t)^2=(a-b)(a+b)
 \le 2\ell_{\{i,j,k\}}/s_k.
\]
Since the left side equals $2R(\Re u-R+t)$ and
$B_{\{i,j\}}=s_is_j$, this yields \eqref{eq:pairloss}.
Finally Cauchy--Schwarz gives
$\Re\E[(Z_i-r_i)(Z_j-r_j)]\ge-s_is_j$, proving the lower bound.
\end{proof}

The role of a third coordinate is now explicit: it measures the
reverse-triangle loss of a pair. Pairwise modulus information alone
would not determine the phase of its bilinear covariance.

For later estimates define
\begin{equation}\label{eq:conditioning}
 r_* =\cos(\theta+\omega_d),\qquad s_* =\sin(\theta-\omega_d),
 \qquad \nu_d=\min_{v\in[d(\theta-\omega_d),d(\theta+\omega_d)]}\sin v,
 \qquad M_d=\frac{1+(r_*^2s_*)^{-1}}{\nu_d s_*^2}.
\end{equation}
These are positive, finite quantities on a geometrically defined
interval. Lemmas~\ref{lem:angles} and \ref{lem:inherit} imply
\begin{equation}\label{eq:normalizedpair}
 0\le1+\Re\E[X_iX_j]\le M_d\Delta,
 \qquad X_i=\frac{Z_i-r_i}{s_i},\quad i\ne j,
 \qquad \E X_i=0,\quad\E|X_i|^2\le1.
\end{equation}
Indeed, use \eqref{eq:pairloss}, \eqref{eq:telescoping},
$\ell_{[d]}\le\Delta$, and $r_i\ge r_*$, $s_i\ge s_*$.
The constants do not depend on the number of steps in a subproduct chain.

\section{Three coordinates select one almost fair sign}\label{sec:sign}
Normalize the centered coordinates as in \eqref{eq:normalizedpair}.
The relations $X_i\simeq-\overline{X_j}$ are compatible on a triangle
only if their common fluctuation is nearly imaginary. The unit disk
then fixes its imaginary magnitude. This is a quantitative statement,
not an invocation of the exact equality classification.

For convenience put
\begin{equation}\label{eq:signconstants}
 J_*=\frac92+2\left(1+\frac4{s_*}\right)^2,\qquad
 H_d=2dJ_*M_d+2A_d^{\rm ang},\qquad
 G_d=\frac{4\sqrt{2M_d}}{s_*}.
\end{equation}
The numerical coefficients below come only from the triangle and
Cauchy--Schwarz inequalities; they are not claimed optimal.

\begin{lemma}[Quantitative common-sign recovery]\label{lem:sign}
Every normalized law with $\Delta\le\delta_d$ has, on its original
probability space, a sign $\sigma\in\{-1,1\}$ satisfying
\begin{equation}\label{eq:signestimate}
 \E\sum_i|Z_i-e^{i\sigma\theta}|^2\le H_d\Delta,
 \qquad |\E\sigma|\le G_d\sqrt\Delta.
\end{equation}
More precisely, before equalizing the angles,
\begin{equation}\label{eq:unequalatoms}
 \E\sum_i|Z_i-(r_i+i\sigma s_i)|^2
 \le dJ_*M_d\Delta.
\end{equation}
\end{lemma}
\begin{proof}
Set $\epsilon=M_d\Delta$ and $R_{ij}=X_i+\overline{X_j}$.
Equation~\eqref{eq:normalizedpair} gives
\begin{equation}\label{eq:triangleL2}
 \|R_{ij}\|_{L^2}^2\le2\epsilon,
 \qquad 1-\E|X_i|^2\le2\epsilon.
\end{equation}
For the second bound, if $v_i=\E|X_i|^2$, then for any $j\ne i$
\[
 1-\sqrt{v_i}\le1-\sqrt{v_iv_j}
 \le1+\Re\E[X_iX_j]\le\epsilon,
\]
and $1-v_i\le2(1-\sqrt{v_i})$.
This argument remains valid when the bounds exceed one.

For distinct $i,j,k$ the exact identity
\[
 2\Re X_i=R_{ij}+\overline{R_{ik}}-\overline{R_{jk}}
\]
yields
\begin{equation}\label{eq:realcontrol}
 \|\Re X_i\|_{L^2}\le3\sqrt{\epsilon/2},\qquad
 \|\Im X_i-\Im X_j\|_{L^2}\le\sqrt{2\epsilon}.
\end{equation}
Only here is a triangle of three different coordinates required.

Write $Z_1=R+iY$ in this paragraph. Its radial deficit is nonnegative,
bounded by one, and has mean
\[
 \E(1-|Z_1|^2)=s_1^2(1-v_1)\le2s_1^2\epsilon.
\]
Since $|R+r_1|\le2$ and
$\|R-r_1\|_{L^2}=s_1\|\Re X_1\|_{L^2}$,
\begin{align*}
 \|Y^2-s_1^2\|_{L^2}
 &\le\|1-|Z_1|^2\|_{L^2}+\|R^2-r_1^2\|_{L^2}\\
 &\le s_1\sqrt{2\epsilon}+2s_1\,3\sqrt{\epsilon/2}
   =4s_1\sqrt{2\epsilon}.
\end{align*}
Define $\sigma=\operatorname{sgn}Y$, choosing either sign at zero.
Division by $|Y|+s_1\ge s_1$ is safe and proves
\begin{equation}\label{eq:imagcontrol}
 \|\Im X_1-\sigma\|_{L^2}\le\frac{4\sqrt{2\epsilon}}{s_1}.
\end{equation}
Together with \eqref{eq:realcontrol}, this implies for every $i$
\[
 \E|X_i-i\sigma|^2
 \le \left\{\frac92+2(1+4/s_*)^2\right\}\epsilon=J_*\epsilon.
\]
Multiplication by $s_i^2\le1$ and summation give
\eqref{eq:unequalatoms}. Since
$|e^{i\sigma\alpha_i}-e^{i\sigma\theta}|
\le|\alpha_i-\theta|$, the squared triangle inequality and
\eqref{eq:anglecontrol} give the first bound in \eqref{eq:signestimate}.
Finally $\E\Im X_1=0$, so \eqref{eq:imagcontrol} gives
$|\E\sigma|\le4\sqrt{2\epsilon}/s_*$. This is the second bound.
\end{proof}

\section{Transport to the equality orbit}\label{sec:transport}
Let $Q_\sigma=\law(a_\sigma)$. Lemma~\ref{lem:sign} first approximates
$P$ by $Q_\sigma$, which need not be fair. The second part of that
lemma controls how much mass must then be moved between its atoms.

The diameter of $\D^d$ is $2\sqrt d$. The given coupling therefore has
\begin{equation}\label{eq:positioncost}
 W_p(P,Q_\sigma)\le
 \begin{cases}
 H_d^{1/2}\Delta^{1/2},&1\le p\le2,\\
 (2\sqrt d)^{1-2/p}H_d^{1/p}\Delta^{1/p},&p\ge2.
 \end{cases}
\end{equation}
Making the sign fair moves exactly $|\E\sigma|/2$ mass over distance
$L_d$. Thus
\[
 W_p(Q_\sigma,P_0)\le L_d(G_d/2)^{1/p}\Delta^{1/(2p)}.
\]
Since $\Delta\le1$, the triangle inequality proves the upper bound
in Theorem~\ref{thm:main} with the explicit sufficient choice
\begin{equation}\label{eq:Kexplicit}
 K_{d,p}=L_d(G_d/2)^{1/p}+
 \begin{cases}
 H_d^{1/2},&1\le p\le2,\\
 (2\sqrt d)^{1-2/p}H_d^{1/p},&p\ge2.
 \end{cases}
\end{equation}
Undoing the coordinate normalization only changes which member of
$\calE_d$ is chosen. The proof does not estimate the distance to a
prescribed unrotated extremizer.

To see that this rate is sharp, it remains to check both curvature
of the objective and transport after minimization over the full orbit.
A cost to $P_0$ alone would not suffice for the second question.

\begin{lemma}[The curvature of changing the weights]\label{lem:curvature}
For the family \eqref{eq:biased}, equations
\eqref{eq:biascurvature}--\eqref{eq:biasdeficit} hold. In particular
\[
 b_d=\frac{(d-1)c^{d-2}s^2}{2C}
             \left(dC-(d-1)c^d\right)>0.
\]
\end{lemma}
\begin{proof}
The exact defect is
\[
 D(P_\eta)=\left|\cos(d\theta)+i\eta\sin(d\theta)
                          -(c+i\eta s)^d\right|.
\]
Using stationarity from \eqref{eq:scalarinputs}, the expression inside
this modulus has expansion
\[
 -C-i(d-1)c^{d-1}s\eta+\binom d2c^{d-2}s^2\eta^2+O_d(\eta^3).
\]
Its squared modulus is an even polynomial in $\eta$, is positive
at zero, and has quadratic coefficient
$(d-1)^2c^{2d-2}s^2-2C\binom d2c^{d-2}s^2$.
The analytic square root gives the expansion with an $O_d(\eta^4)$
remainder. The factored expression for $b_d$ is algebraic.
It is positive because $C>1$ and $c^d\le1$.
\end{proof}

\begin{lemma}[Mass transfer on the full phase orbit]\label{lem:orbitcost}
For every finite $p\ge1$, \eqref{eq:orbitasymptotic} holds.
For $p=2$, the exact identity \eqref{eq:exactW2} holds for all
$|\eta|\le1$.
\end{lemma}
\begin{proof}
The fixed target $P_0$ gives the upper bound
$\dist_{W_p}(P_\eta,\calE_d)^p\le L_d^p|\eta|/2$.
A minimizing target $Q_\eta$ exists because the phase torus is compact
and the transport cost is continuous on the compact support.
As $\eta\to0$, the upper bound and $P_\eta\to P_0$ force
$Q_\eta\to P_0$ in $W_p$.
By compactness of the parametrization, every subsequential limit
has exactly the two atoms $a_+,a_-$ with weights $1/2$.
After a possible interchange of labels the target atoms therefore
approach $a_+$ and $a_-$.
If $\eta>0$, at least $\eta/2$ mass must go from the source atom
$a_+$ to the target near $a_-$, over distance $L_d-o(1)$.
This gives the matching lower bound. For $\eta<0$ the labels are
exchanged. This proves the asymptotic for every finite $p$.

For the exact quadratic cost, put $e=|\eta|$; complex conjugation
allows us to assume $\eta=e\ge0$. Every coupling with a fair
rotated target has matrix
\[
 \begin{pmatrix}
 t&(1+e)/2-t\\[2pt]
 1/2-t&t-e/2
 \end{pmatrix},\qquad e/2\le t\le1/2.
\]
For a fixed coupling, minimizing over each target coordinate phase
turns the total squared cost into $2d(1-|\Gamma(t)|)$, where
\[
 \Gamma(t)=2t-e/2+(1+e/2-2t)\cos(2\theta)
                       +i(e/2)\sin(2\theta).
\]
Both minimizations are over compact sets, so their order can be
interchanged. The norm of this affine function is convex in $t$;
its maximum on the interval is at an endpoint. Their squared norms
differ by
\[
 |\Gamma(1/2)|^2-|\Gamma(e/2)|^2
       =4s^2c^2(1-e)\ge0.
\]
Finally $|\Gamma(1/2)|^2=1-2s^2e+s^2e^2$,
which proves \eqref{eq:exactW2}.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:main}]
The upper estimate was proved in \eqref{eq:positioncost}--\eqref{eq:Kexplicit}.
Lemmas~\ref{lem:curvature} and \ref{lem:orbitcost} imply
\eqref{eq:biasdeficit}--\eqref{eq:exactW2} and the positive finite
limit \eqref{eq:limitratio}. If the exponent in \eqref{eq:main}
were any larger, this family would contradict the estimate as
$\eta\to0$. Thus the exponent is optimal even on the full orbit.
\end{proof}

The exact quadratic formula in particular distinguishes fixed-target
cost from orbit cost. For $0<|\eta|<1$, optimizing the phases makes
the cost strictly smaller than $2ds^2|\eta|$, while leaving its
leading coefficient unchanged:
\[
 \dist_{W_2}(P_\eta,\calE_d)^2
 =2ds^2|\eta|-ds^2c^2\eta^2+O_d(|\eta|^3).
\]
No such exact formula for general $p$ is asserted.

\section{Consequences and the scope of the metric}\label{sec:scope}

\subsection*{All prescribed unequal means: a quantitative equality orbit}
The universal stability theorem varies both the means and the joint law.
For a prescribed interior vector of means the angular localization step
is unnecessary. The remaining pair-covariance mechanism and
three-coordinate sign synchronization work with unequal angles and
yield a distinct, explicitly conditioned theorem.

\begin{theorem}[Stability at fixed mean moduli]
\label{thm:unequal-stability}
Let $d\ge3$, $0<r_i<1$, $\alpha_i=\arccos r_i$ and
$S=\sum_i\alpha_i<\pi$. Suppose $Z_i\in\D$ have
$\E Z_i=r_i$ and joint law $P$. Define
\[
 B_r=\prod_i r_i-\cos S,\qquad
 \Delta_r=B_r-\left|\E\prod_iZ_i-\prod_i r_i\right|,
\]
and let $P_r$ be the fair two-atom law of
$(e^{i\alpha_i})_i$ and $(e^{-i\alpha_i})_i$.
For every finite $p\ge1$ there is an explicit $K_{r,p}<\infty$,
depending only on $r,p$, such that
\begin{equation}\label{eq:unequal-stability}
 W_p(P,P_r)\le K_{r,p}\Delta_r^{1/(2p)}.
\end{equation}
For complex means the corresponding assertion holds after rotating
each coordinate by the phase of its mean.
In particular, zero deficit forces the common-sign equality law.
\end{theorem}
\begin{proof}
We give the constants to expose the dependence on the boundary of
the prescribed-mean regime. Put $s_i=\sin\alpha_i$,
$s_*=\min_i s_i$, and
\[
 M_r=\max_{\substack{i,j,k\ \mathrm{pairwise\ distinct}}}
 \frac{\sin(\alpha_i+\alpha_j)+
       \sin(\alpha_i+\alpha_j+\alpha_k)/(r_ir_js_k)}
       {\sin S\,s_is_j}.
\]
All denominators are positive. For a subset $I$ denote
$\ell_I=(\prod_{i\in I}r_i-\cos\sum_{i\in I}\alpha_i)
 -|\E\prod_{i\in I}Z_i-\prod_{i\in I}r_i|$.
The telescoping inequality \eqref{eq:telescoping} gives
$\ell_I\le(\sin S_I/\sin S)\Delta_r$.
Combining it with the exposed covariance inequality
\eqref{eq:pairloss}, for $X_i=(Z_i-r_i)/s_i$ we obtain
\begin{equation}\label{eq:unequal-pair-control}
 0\le1+\Re\E(X_iX_j)\le M_r\Delta_r,
 \quad i\ne j,\qquad
 \E X_i=0,\ \E|X_i|^2\le1.
\end{equation}
The proof of Lemma~\ref{lem:sign} uses precisely these pair bounds
and the lower bound $s_*>0$; it does not require equal angles.
Repeating its three-coordinate identity gives a sign $\sigma$ such that,
with $J_r=\frac92+2(1+4/s_*)^2$,
\[
 \E\sum_i|Z_i-(r_i+i\sigma s_i)|^2
       \le dJ_rM_r\Delta_r,
 \qquad |\E\sigma|\le\frac{4\sqrt{2M_r}}{s_*}\sqrt{\Delta_r}.
\]
For transparency, the identity is
$2\Re X_i=(X_i+\bar X_j)+\overline{(X_i+\bar X_k)}
-\overline{(X_j+\bar X_k)}$;
it first controls the real parts, then the imaginary parts select
one common sign. The unit-disk variance bound fixes their magnitudes.

Let $Q_\sigma$ be the resulting (possibly unfair) two-atom law,
$D=2\sqrt d$ the diameter of $\D^d$, and
$L_r=2(\sum_i s_i^2)^{1/2}$ the distance between the two target atoms.
For $0\le\Delta_r\le1$, the standard bounded-diameter interpolation
and exact transport of excess sign mass show that
\[
 W_p(P,P_r)\le
 \left[A_{r,p}+
 L_r\left(\frac{2\sqrt{2M_r}}{s_*}\right)^{1/p}\right]
 \Delta_r^{1/(2p)},
\]
where
\[
 A_{r,p}=\begin{cases}
 (dJ_rM_r)^{1/2},&1\le p\le2,\\
 D^{1-2/p}(dJ_rM_r)^{1/p},&p\ge2.
 \end{cases}
\]
For $\Delta_r\ge1$, simply use $W_p(P,P_r)\le D$.
The maximum of $D$ and the displayed bracket is a valid $K_{r,p}$.
The final equality assertion follows by setting $\Delta_r=0$.
\end{proof}

\begin{corollary}[Global version of the universal local estimate]
\label{cor:global-stability}
Let $K_{d,p}$ and $\delta_d>0$ be any valid constants in
Theorem~\ref{thm:main}. Then, for every law $P$ on $\D^d$,
\[
 \operatorname{dist}_{W_p}(P,\calE_d)
 \le\max\left\{K_{d,p},2\sqrt d\,\delta_d^{-1/(2p)}\right\}
         \Delta(P)^{1/(2p)}.
\]
The global extension uses only the bounded diameter; it does not
assert a sharp global constant.
\end{corollary}
\begin{proof}
Use Theorem~\ref{thm:main} when $\Delta(P)\le\delta_d$.
Otherwise $\operatorname{dist}_{W_p}(P,\calE_d)\le2\sqrt d$,
which is bounded by the second coefficient times
$\Delta(P)^{1/(2p)}$.
\end{proof}

\begin{corollary}[The observable phase law on a torus]
\label{cor:phase-torus}
Let $X=(X_1,\dots,X_d)$ have any joint real law, and
choose a \emph{particular} frequency vector $t$ for which
\[
 \left|\varphi_X(t)-\prod_j\varphi_{X_j}(t_j)\right|
 \ge C_d-\Delta,\quad0\le\Delta\le\delta_d.
\]
Then the law of $(t_1X_1,\dots,t_dX_d)$ modulo $2\pi$ is within
$\frac\pi2K_{d,p}\Delta^{1/(2p)}$ in $W_p$ for the product
shortest-arc metric on $(\R/2\pi\mathbb Z)^d$ of a rotated common-sign
two-point orbit $\pm\theta_d$.
\end{corollary}
\begin{proof}
Apply Theorem~\ref{thm:main} to $Z_j=e^{it_jX_j}$,
which is supported on the unit circle. For any two unit points,
shortest-arc distance is at most $\pi/2$ times chord distance;
apply this coordinatewise to a coupling with an orbit law.
The hypothesis concerns the \emph{specified} $t$; near-maximality of
a global supremum by itself gives no information at an arbitrary
other frequency.
\end{proof}
Let $Q_{\omega,\tau}=(U_\omega)_\#P_\tau$ and define the structured
error
\begin{equation}\label{eq:structured}
 \mathfrak s_d(P)=\inf_{\omega\in\T^d,\ |\tau|\le1}
            \bigl\{W_2(P,Q_{\omega,\tau})+|\tau|/2\bigr\}.
\end{equation}
This is a discrepancy from the fair family with separate location
and weight costs, not a newly claimed metric on all probability laws.

\begin{corollary}[Separate the location and the mass]\label{cor:structured}
For fixed $d\ge3$,
\[
 \mathfrak s_d(P)\le(\sqrt{H_d}+G_d/2)\sqrt{\Delta(P)}
 \quad\text{when }\Delta(P)\le\delta_d,
 \qquad
 \mathfrak s_d(P_\eta)=\tfrac12|\eta|+O_d(\eta^2).
\]
Thus the square-root exponent for this structured error is optimal,
whereas the optimal exponent for ordinary $W_2$ is $1/4$.
The main theorem also implies qualitative weak and
bounded-Lipschitz stability on the whole polydisk, not merely on its
distinguished torus.
\end{corollary}
\begin{proof}
The constructed skeleton and its bias give the upper bound directly
from \eqref{eq:signestimate}. For $P_\eta$, choosing the same biased
skeleton gives $\mathfrak s_d(P_\eta)\le|\eta|/2$.
A minimizer in \eqref{eq:structured} exists by compactness.
For $\eta\to0$ its cost is at most $|\eta|/2$, so its weight
parameter $\tau$ tends to zero and its law tends to $P_0$.
After relabelling, its two atoms approach $a_+,a_-$.
Replace $\tau$ by $-\tau$ when labels are interchanged; this
does not change its absolute value or the objective. Mass balance gives
\[
 W_2(P_\eta,Q_{\omega,\tau})^2
       \ge\tfrac12|\eta-\tau|(L_d-o(1))^2.
\]
The left side is at most $\eta^2/4$, so
$|\eta-\tau|=O_d(\eta^2)$ and
$|\tau|/2\ge|\eta|/2-O_d(\eta^2)$.
This proves the asymptotic and, by \eqref{eq:biasdeficit}, its
optimal exponent. Finally, any bounded 1-Lipschitz test function
has expectation difference at most a coupling's mean distance.
The $p=1$ case therefore implies bounded-Lipschitz and weak stability.
\end{proof}

The same example explains why more accurate scalar branch data do
not, by themselves, remove the mass obstruction. Its common mean
modulus and normalized mean angle satisfy
\begin{align*}
 r(\eta)&=\sqrt{c^2+s^2\eta^2},\\
 \arccos r(\eta)&=\theta-\frac{s}{2c}\eta^2+O_d(\eta^4),\\
 \tan^2(\arccos r(\eta))
   &=\tan^2\theta-\frac{s^2}{c^4}\eta^2+O_d(\eta^4).
\end{align*}
The angular and algebraic branch coordinates are therefore within
$O_d(\Delta(P_\eta))$ of their optimum, yet the sharp quarter-power
transport obstruction persists. Knowledge of the atom locations or
of the stationary algebraic branch cannot improve a uniform exponent
on a subclass that still contains these weight perturbations.
This does not exclude improvement after imposing an additional fairness
condition. The critical-polynomial
interpretation itself belongs to \cite[Corollary~4.2]{P01}; generic
near-optimal angles are not asserted to solve that polynomial.

The estimate is for fixed dimension and finite Wasserstein order.
We have not determined the optimal coefficient $K_{d,p}$, its optimal
dependence on $d$, or a dimension-uniform neighborhood of equality.
The equality family at $d=2$ is larger, and no $d=2$ theorem is claimed
here. There is no analogous vanishing $W_\infty$ estimate on this
family. If $\eta\ne0$, its heavier source atom must send positive mass
to both atoms of every fair target. These target atoms are $L_d$ apart,
so the triangle inequality gives
$\dist_{W_\infty}(P_\eta,\calE_d)\ge L_d/2$.
Thus arbitrarily small excess mass still crosses a nonvanishing gap.

Nor does this theorem recover a real law from its phases
$Z_j=e^{it_jX_j}$: the exponential map is periodic. Transport of
marginals to a jointly mixable family is a different problem, with
a different target set; no exponent for that problem follows from
\eqref{eq:main}. Statistical conclusions likewise require their own
sampling and uniform-error hypotheses.

\subsection*{Final sharpness complement at prescribed means}
\paragraph{Why the fixed-mean transport exponent cannot improve.}
The nonuniform constants in Theorem~\ref{thm:unequal-stability}
depend on the prescribed vector of means, but its exponent is forced
by a geometric obstruction: a small imbalance in the weights of two
well-separated atoms costs order $|\eta|^{1/p}$ in transport while
its extremal deficit can be of order $\eta^2$.
\begin{proposition}[Sharp exponent for every interior mean vector]
\label{prop:unequal-sharp-exponent}
For every fixed $d\ge3$, $1\le p<\infty$, and vector
$0<r_i<1$ with $\sum_i\arccos r_i<\pi$, the exponent
$1/(2p)$ in Theorem~\ref{thm:unequal-stability} cannot be
replaced by any larger exponent uniformly over all admissible laws
with these same prescribed means.
\end{proposition}
\begin{proof}
Write $\alpha_i=\arccos r_i$. For $|\eta|$ small, the implicit
function theorem gives smooth angles $\varphi_i(\eta),\psi_i(\eta)$
with both equal to $\alpha_i$ at $\eta=0$ and satisfying
\[
 (1+\eta)\sin\varphi_i=(1-\eta)\sin\psi_i,
 \qquad
 (1+\eta)\cos\varphi_i+(1-\eta)\cos\psi_i=2r_i.
\]
The Jacobian of the two equations with respect to the two angles
at $\eta=0$ has determinant $-2\sin\alpha_i\cos\alpha_i\ne0$.
Define $P_\eta$ to have weights $(1+\eta)/2$ and
$(1-\eta)/2$ on the two points
$(e^{i\varphi_i(\eta)})_{i=1}^d$ and
$(e^{-i\psi_i(\eta)})_{i=1}^d$. Every coordinate mean is
exactly $r_i$. At $\eta=0$ this is the fair extremizer $P_r$.
The nonnegative fixed-mean deficit $\Delta_r(P_\eta)$ is smooth
in $\eta$ near zero: the complex defect inside its absolute value
is nonzero at $\eta=0$ because $\prod r_i>\cos(\sum\alpha_i)$.
It has its minimum zero at the interior point $\eta=0$, so
\[ \Delta_r(P_\eta)=O(\eta^2). \]
The source atoms remain within $O(|\eta|)$ of the two target
atoms, whose separation is
$L_r=2(\sum_i\sin^2\alpha_i)^{1/2}>0$.
For $\eta>0$, any transport to the fair law $P_r$ must carry
at least $\eta/2$ mass from the heavier source cluster to the
opposite target cluster. Thus
\[
 W_p(P_\eta,P_r)^p\ge
 \frac\eta2\bigl(L_r-O(\eta)\bigr)^p,
 \qquad W_p(P_\eta,P_r)\gtrsim_r\eta^{1/p}.
\]
If a larger exponent $\beta>1/(2p)$ held, it would force
$\eta^{1/p}\lesssim \Delta_r(P_\eta)^\beta
 =O(\eta^{2\beta})$, an impossibility as $\eta\downarrow0$.
\end{proof}

In summary, the sharp fixed-mean profile carries a quantitative loss
through partial products. A third coordinate converts that loss
into common-sign rigidity. Angular location is controlled on the
square-root scale, but fairness of the two masses is the final
constraint. Transporting that mass determines the sharp exponent,
and optimization over the equality orbit does not change it.

\section*{AI-assisted preparation}
AI-based tools were used for language editing, symbolic and numerical cross-checks, and document organization. The author is solely responsible for the mathematical statements, proofs, attributions, and conclusions. Computational checks are supplementary and do not replace the analytic arguments.

\end{document}